\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
  a4paper,
]{article}
\usepackage{xcolor}
\usepackage[margin=2.2cm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\allowdisplaybreaks
\AtBeginDocument{\hypersetup{pdftitle={An exact moment criterion for survival under renewed spatial catastrophes},pdfauthor={HUANG Man}}}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={An exact moment criterion for survival under renewed spatial catastrophes},
  colorlinks=true,
  linkcolor={blue},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={blue},
  pdfcreator={LaTeX via pandoc}}

\title{An exact moment criterion for survival under renewed spatial
catastrophes}
\author{}
\date{}

\begin{document}
\maketitle

\textbf{HUANG Man}\\
Independent Researcher, Shanghai, China\\
Corresponding author: huangman@technocentrics.com\\
ORCID: https://orcid.org/0009-0003-3809-5105

\textbf{Preprint \textbar{} Version 1 \textbar{} 3 November 2026}

\textbf{Repository preparation (10 November 2026).} Mathematical text and references follow Zenodo v1, \url{https://doi.org/10.5281/zenodo.23911961}. This package uses portable TeX fonts and adds provenance disclosures. The original source and finite diagnostics remain available at the same DOI.

\subsection{Abstract}\label{abstract}

We prove an exact moment criterion for survival in a binary growth
process subject to independently renewed spatial catastrophes. Occupied
sites spread through a finite set of allowed increments on the integer
lattice, and Poisson catastrophes with unbounded cube sizes empty all
occupied sites in each affected cube. Under finite one-site hitting
intensity, a positive finite-seed survival phase exists if and only if
the cube-size measure has a finite moment of order one more than the
spatial dimension. The divergent endpoint yields extinction at every
positive intensity. The proof centres on a one-dimensional
positive-phase construction for connected interval errors under a finite
second moment. Extremal-path resampling gives a conditional correlation
inequality, which controls exact interval insertion counts and a
finite-history potential. Coordinate restriction and envelope covering
then establish the criterion in every dimension. We also prove the
bulk-to-seed reversal identity and extend the criterion to uniformly fat
shapes. For the one-sided one-dimensional rule, the stationary hole
density has a quadratic dilute expansion under the same second-moment
condition. Its excess over independently eroded Poisson events is
strictly positive at every positive intensity, with an explicit
quadratic coefficient in the dilute limit.

\textbf{Keywords:} interacting particle systems; spatial catastrophes;
survival criterion; dependent percolation; probabilistic cellular
automata

\textbf{MSC2020:} 60K35; 60G55; 82B43.

\subsection{1. Introduction}\label{introduction}

Spatially extended catastrophes couple the loss of sites that could
otherwise sustain one another. We study how their size distribution
controls survival in a binary growth process. At each integer time,
occupied sites spread by a finite additive recovery rule. An independent
Poisson field of cube-shaped catastrophes then empties the affected
sites. This update combines finite-speed recovery with the spatial
dependence created by a shared catastrophe.

Destructive geometry affects survival in contact processes with cube and
hyperplane catastrophes {[}8{]}. Poisson hail connects spatial extent to
stability through jobs that occupy regions and retain service
requirements {[}1{]}. Foss, Konstantopoulos and Mountford establish
small-arrival-rate stability under moments of order dimension plus one
plus a positive margin, together with lower-moment instability examples
{[}3{]}. Mountford and Wang further analyse power-law stability regions
{[}10{]}. These results supply the space-time moment perspective for the
binary survival problem studied here. For the binary survival problem,
we obtain the exact moment order \(d+1\): finiteness gives a
low-intensity survival phase, and divergence gives extinction at every
positive intensity.

We prove a necessary-and-sufficient moment condition that includes the
divergent endpoint. For cubes in dimension \(d\), the standing
local-finiteness assumption is a finite \(d\)th size moment, while a
nonempty low-intensity survival phase exists exactly when the
\((d+1)\)st size moment is finite. A covering catastrophe can kill every
possible descendant of a finite seed, giving necessity. Sufficiency
reduces to the one-dimensional process through a coordinate line. The
central estimate establishes a positive phase for unbounded interval
errors under a finite second moment. A bounded law and a borderline
heavy-tailed law can have the same one-site hitting probabilities while
lying on opposite sides of this existence criterion.

Stability under local noise supplies the methodological starting point.
Toom constructs stable local automata under small independent update
noise {[}12{]}. Gács and Törmä treat errors satisfying an exponential
bound on every prescribed finite set of error sites {[}4{]}. Hartarsky
reproves the one-dimensional eroder criterion under sufficiently small
independent deaths (Theorem 1.9) {[}5{]}. Hartarsky and Toninelli give
exponential tail bounds for space-time zero-state cluster diameters in
the upper invariant trajectory under small independent deaths (Corollary
9.5) {[}6{]}, and Swart, Szabó and Toninelli develop Toom-contour
estimates for local noisy dynamics {[}11{]}. Polynomial interval tails
can violate this exponential error bound. For example, in one dimension
take size masses \(\nu_r=Cr^{-4}\) with \(C>0\). The second size moment
is finite, yet at any positive intensity \(\rho\) a specified interval
of integer length \(L\ge2\) is emptied with probability at least
\(1-e^{-\rho CL^{-4}}\) (a single anchor gives this bound; summing over
all anchors gives a covering intensity of order \(L^{-2}\)), which
eventually exceeds \(\epsilon^L\) for every fixed \(0<\epsilon<1\). The
construction below supplies a positive-phase estimate uniform in the
interval-length cutoff.

Hilário, Sá, Sanchis and Teixeira establish directed survival in a
layered environment with geometric defects and a common random
edge-opening propensity within each forward layer, for sufficiently weak
defects and sufficiently high base opening probability (Theorem 8.2)
{[}7{]}. In our process, spatial dependence is generated by connected
Poisson deletion events of unbounded sizes. To handle those events, we
adapt the alternating leftmost/rightmost-path resampling argument of van
den Berg, Häggström and Kahn {[}2{]}. Connectedness permits a left/right
classification relative to a surviving path. The resulting conditional
correlation bound controls an exact insertion count, and a
finite-history potential gives the positive phase before a stationary
limit is used.

Section 2 states the model, the moment criterion and the reversal
identity. Section 3 develops the one-dimensional positive-phase proof;
Section 4 combines it with covering and path counting to prove the cube
criterion. Sections 5 and 6 give the stationary density expansion and
the shape extension.

\subsection{2. Model and main results}\label{model-and-main-results}

\subsubsection{2.1. Space, size measure and catastrophe
field}\label{space-size-measure-and-catastrophe-field}

Let \(d\) be a positive integer. Sites are the points of the lattice
\(\mathbb Z^d\), and \(0=(0,\ldots,0)\) denotes its origin. Write
\(e_1=(1,0,\ldots,0)\) for the first coordinate unit vector. Fix a
finite set \(G\subset\mathbb Z^d\) containing \(0\) and \(e_1\). The
elements of \(G\) are the allowed displacement vectors in one growth
step. In particular, the displacement \(0\) allows occupancy to persist
at its present site before the next catastrophe.

Let \(\mathcal R=\{2,3,\ldots\}\), equipped with the power-set
sigma-algebra, be the space of catastrophe sizes. Fix a nonnegative
measure \(\nu\) on \(\mathcal R\) and write \(\nu_r=\nu(\{r\})\). The
measure is not required to be a probability measure. Define its moments,
allowing the value \(+\infty\), by

\[
S_j=\sum_{r\in\mathcal R}r^j\nu_r,\qquad j\in\mathbb Z_{\ge0}. \tag{1}
\]

Our standing model assumption is \(0<S_d<\infty\). It implies that every
\(\nu_r\) is finite and that \(\nu\) is a finite, nonzero measure. The
higher moment \(S_{d+1}\) may be infinite. The intensity parameter
\(\rho\) ranges over \([0,\infty)\); the measure \(\nu\) and the growth
rule \(G\) remain fixed when \(\rho\) varies.

For each time \(t\in\mathbb Z\), anchor \(l\in\mathbb Z^d\) and size
\(r\in\mathcal R\), let \(N_{t,l,r}\) be a Poisson random variable with
mean \(\rho\nu_r\). These variables are mutually independent. A mark is
one occurrence counted by \(N_{t,l,r}\). The associated lattice cube is
\(B(l,r)=l+\{0,\ldots,r-1\}^d\). The catastrophe set at time \(t\) is

\[
D_t=\bigcup_{\substack{l\in\mathbb Z^d,\ r\in\mathcal R:N_{t,l,r}\ge1}}B(l,r).
\]

A catastrophe empties all occupied sites in its cube. It leaves the
lattice in place, and those sites can become occupied again through
later growth. Multiple marks of the same type have the same effect as
one mark. The fields \(D_t\) are independent and identically distributed
in time. A \emph{time layer} is \(\mathbb Z^d\times\{t\}\); ``row''
below is an abbreviation for one such time layer, not for a spatial line
within \(\mathbb Z^d\).

For any fixed site \(x\), exactly \(r^d\) anchors \(l\) satisfy
\(x\in B(l,r)\): in each coordinate, \(l_i\) can take the \(r\) values
\(x_i-r+1,\ldots,x_i\). Thus the total number of marks whose cubes
contain \(x\) at one time has Poisson mean \(\rho S_d\). It is finite
almost surely, and the probability that \(x\) avoids that catastrophe
layer is \(p_0=\exp(-\rho S_d)\). This local finiteness also holds
simultaneously on every finite space-time set.

\subsubsection{2.2. The occupied-set Markov chain and its
paths}\label{the-occupied-set-markov-chain-and-its-paths}

For a deterministic initial set \(B\subseteq\mathbb Z^d\), define the
occupied-set process \((A_t^{B,G})_{t\in\mathbb Z_{\ge0}}\) by
\(A_0^{B,G}=B\) and

\[
A_{t+1}^{B,G}=(A_t^{B,G}+G)\setminus D_{t+1},\qquad
A+G=\{x+g:x\in A,\ g\in G\}. \tag{2}
\]

The order of operations is growth first, followed by the catastrophe at
the new time. The prescribed initial state at time \(0\) is not
subjected to \(D_0\). Under the indicator representation
\(A\leftrightarrow(\mathbf1_{\{x\in A\}})_{x\in\mathbb Z^d}\), the state
space is \(\{0,1\}^{\mathbb Z^d}\) with its product sigma-algebra.
Independence of \(D_{t+1}\) from the preceding layers makes (2) a
time-homogeneous discrete-time Markov chain. The empty set is absorbing.

We also use processes started at other integer times. For \(m\le t\),
write \(A_{m,t}^{B,G}\) for the same recursion, with state \(B\)
prescribed at time \(m\) and catastrophe layers \(m+1,\ldots,t\)
applied. Thus \(A_t^{B,G}=A_{0,t}^{B,G}\). A \emph{finite-seed process}
has a finite, nonempty initial set \(B\). The single-seed process has
\(B=\{0\}\); the corresponding prescribed space-time point \((0,0)\) is
called its root. The phrase ``untested initial layer'' means precisely
that the recursion starts with the prescribed state and first applies
\(D_1\).

An allowed path from time \(m\) to time \(t\) is a sequence
\((x_k)_{k=m}^t\) with \(x_{k+1}-x_k\in G\). It is open if
\(x_k\notin D_k\) for \(m<k\le t\). Its initial point is not tested
against \(D_m\). Induction in (2) shows that \(x\in A_{m,t}^{B,G}\)
exactly when an open path starts at some \(x_m\in B\) and ends at
\(x_t=x\). At a fixed time horizon, the possible predecessors of
finitely many terminal sites form a finite set because \(G\) is finite.
These predecessor sites, with their times, form the backward cones used
below. Although infinitely many mark types can meet a cone, their total
number of active marks is finite almost surely by local finiteness.

Let \(\Pr\) denote probability over the catastrophe field. For the
single-seed process define

\[
s_t^G(\rho)=\Pr(A_t^{\{0\},G}\ne\varnothing),\qquad
s_\infty^G(\rho)=\lim_{t\to\infty}s_t^G(\rho),\qquad
\rho_c^G=\sup\{\rho>0:s_\infty^G(\rho)>0\}. \tag{3}
\]

The limit exists because extinction is absorbing, so the survival events
decrease with \(t\). We set the supremum of the empty set equal to zero.
Poisson thinning couples all intensities so that increasing \(\rho\)
adds catastrophes and decreases occupancy; consequently
\(s_\infty^G(\rho)\) is nonincreasing. Translation invariance gives the
same single-seed survival probability from any site.

\subsubsection{2.3. The upper stationary
field}\label{the-upper-stationary-field}

Use the two-sided time environment already defined. At a fixed
observation time \(t\), the sets \(A_{m,t}^{\mathbb Z^d,G}\) decrease as
\(m\) tends to \(-\infty\). Indeed, the process started at an earlier
time has a subset of \(\mathbb Z^d\) when it reaches the later initial
time, and the update map preserves set inclusion. Define

\[
A_t^{*,G}=\bigcap_{m<t}A_{m,t}^{\mathbb Z^d,G},\qquad
\theta_d^G(\rho)=\Pr(0\in A_0^{*,G}).
\]

Each site's update depends on finitely many predecessors. For decreasing
sets, this finite dependence allows the update to pass through the
intersection, so \((A_t^{*,G})_{t\in\mathbb Z}\) satisfies (2). Its law
is stationary in time and invariant under spatial translations, since
its construction commutes with those shifts of the independent
environment. We call its one-time law the \emph{upper invariant
distribution}. In the one-dimensional hole representation, we write
\(H_t^*=\mathbb Z\setminus A_t^{*,\{0,1\}}\) and use \(H^*=H_0^*\) when
only one time is under consideration.

Time-shift invariance of the environment gives
\(\Pr(0\in A_T^{\mathbb Z^d,G})=\Pr(0\in A_{-T,0}^{\mathbb Z^d,G})\).
Therefore these probabilities decrease to \(\theta_d^G(\rho)\). A
positive value of this density is what we mean by a positive upper
occupied phase.

\subsubsection{2.4. Moment criterion and
reversal}\label{moment-criterion-and-reversal}

\textbf{Theorem 2.1 (exact survival moment criterion).} For the Markov
chain (2), under the standing assumption \(0<S_d<\infty\),

\[
\rho_c^G>0\quad\Longleftrightarrow\quad S_{d+1}<\infty. \tag{4}
\]

If \(S_{d+1}<\infty\), set \(A_*^{(d)}=(S_d+S_{d+1})/2\). Then

\[
\frac1{32A_*^{(d)}}\le\rho_c^G\le\frac{\log|G|}{S_d}. \tag{5}
\]

If \(S_{d+1}=\infty\), then for every \(\rho>0\) and every deterministic
finite initial set \(B\), the process \(A_t^{B,G}\) reaches the empty
set in finite time almost surely.

\textbf{Lemma 2.2 (reversal).} For every \(\rho\ge0\) and integer
\(T\ge1\),

\[
\Pr(0\in A_T^{\mathbb Z^d,G})=e^{-\rho S_d}s_{T-1}^G(\rho),\qquad
\theta_d^G(\rho)=e^{-\rho S_d}s_\infty^G(\rho). \tag{6}
\]

\textbf{Proof.} The terminal site \(0\) must avoid \(D_T\). This event
has probability \(e^{-\rho S_d}\) and is independent of all earlier
layers. After removing this terminal test, reverse and reflect a path
\((x_0,\ldots,x_T)\) ending at \(x_T=0\) by putting \(y_k=-x_{T-k}\) for
\(0\le k\le T-1\). Its initial site is \(y_0=0\), and its increments
remain in \(G\), because \(y_k-y_{k-1}=x_{T-k+1}-x_{T-k}\). Its tested
layers are the reflected layers \(-D_{T-1},\ldots,-D_1\), in that order.
Reflection sends \(B(l,r)\) to \(B(-l-(r-1)\mathbf1,r)\), where
\(\mathbf1=(1,\ldots,1)\). This is a bijection of anchors at each size.
Reflection and reversal of the independent layers therefore preserve
their joint law.

Conversely, a single-seed path with \(T-1\) tests determines
\(x_1,\ldots,x_T\); taking \(x_0=x_1\) supplies the remaining initial
step because \(0\in G\) and the initial state is fully occupied. Thus
the two path-existence events agree under the transformation, proving
the finite-time identity. The limits in (3) and Section 2.3 give the
density identity.

For completeness, survival at every finite time is equivalent to an
infinite open path from the seed. The tree of finite open paths is
finitely branching because \(G\) is finite. If it has a vertex at every
depth, König's lemma gives an infinite branch. \(\square\)

\textbf{Corollary 2.3 (power-law boundary and equal local exposure).} If
\(\nu_r=Cr^{-p}\) with \(C>0\), the standing assumption holds exactly
when \(p>d+1\). Within that domain,

\[
\rho_c^G=0\quad(d+1<p\le d+2),\qquad
\rho_c^G>0\quad(p>d+2). \tag{7}
\]

There are two size measures with the same value of \(S_d\), and hence
the same one-site no-hit probability at every intensity, for which the
answers to whether \(\rho_c^G>0\) differ.

\textbf{Proof.} The series defining \(S_j\) converges exactly when
\(p>j+1\). At \(p=d+2\), the series for \(S_{d+1}\) is harmonic. To
obtain equal exposure, rescale a nonzero bounded-support measure and the
measure with masses \(r^{-(d+2)}\) to give them the same \(S_d\).
Theorem 2.1 yields a positive critical intensity for the former and zero
for the latter. \(\square\)

\subsection{3. Positive phase for interval
catastrophes}\label{positive-phase-for-interval-catastrophes}

\subsubsection{3.1. Hole process and finite
histories}\label{hole-process-and-finite-histories}

For this section, \(d=1\) and \(G=\{0,1\}\). All spatial intervals have
integer endpoints: \([a,b]\) means \(\{a,a+1,\ldots,b\}\) when
\(a\le b\), and the empty set otherwise. Starting from full occupancy,
define the hole process by
\(H_t=\mathbb Z\setminus A_t^{\mathbb Z,\{0,1\}}\) for integers
\(t\ge0\). A site is called closed if it is a hole and open if it is
occupied. For a set \(H\), put \(H+1=\{x+1:x\in H\}\). Taking
complements in (2) gives \(H_0=\varnothing\) and

\[H_{t+1}=E(H_t)\cup D_{t+1},\qquad E(H)=H\cap(H+1).\tag{8}\]

Replacing the interval field by independent single-site errors gives the
classical Stavskaya rule {[}13,14{]}. Here the independent error
coordinates are interval types.

Let \(\beta_t=\Pr(0\in H_t)\), \(u_t=1-\beta_t\), and
\(h_{j,t}=\Pr([0,j-1]\subset H_t)\). The one-time laws of \(H_t\)
increase with \(t\): they can be represented by the nested fields
\(\mathbb Z\setminus A_{-t,0}^{\mathbb Z,\{0,1\}}\) of Section 2.3. This
is a coupling of different initial times at one observation time;
successive fields along a forward sample path need not be nested. Their
limit is \(H^*\); write \(\beta=\Pr(0\in H^*)=\lim_t\beta_t\) and
\(u=1-\beta\). Define

\[V(r)=\frac{r(r+1)}2,\qquad A_*=\sum_r\nu_rV(r)=\frac{S_2+S_1}2,\qquad c=\rho A_*.\]

\textbf{Proposition 3.1 (uniform finite-history estimate).} If
\(S_2<\infty\) and \(0<c\le1/32\), then

\[\sup_{t\ge0}\beta_t\le\frac{1-\sqrt{1-8c}}2<\frac12.\tag{9}\]

Consequently the upper occupied phase has positive density. The case
\(\rho=0\) is immediate. We prove the proposition after establishing its
correlation and insertion tools.

\subsubsection{3.2. Conditional
correlation}\label{conditional-correlation}

Association of independent ordered coordinates provides the correlation
tool for the construction. For one ordered coordinate \(U\) and an
independent copy \(U'\), bounded increasing functions satisfy \[
\operatorname{Cov}(f(U),g(U))
=\tfrac12\mathbb E[(f(U)-f(U'))(g(U)-g(U'))]\ge0.
\] For finitely many independent ordered coordinates, condition on the
last coordinate. The conditional covariance is nonnegative by induction,
and the covariance of the two conditional means is nonnegative by the
one-coordinate identity. This proves association by the law of total
covariance. The conclusion covers both Poisson counts and uniform or
Bernoulli update variables. For countably many coordinates, conditional
expectations on the first \(n\) coordinates retain monotonicity and
converge in \(L^2\) for bounded functions, so the inequality passes to
the limit. Oppositely monotone functions have nonpositive covariance by
applying association to \(f\) and \(-g\).

\textbf{Lemma 3.2 (conditional left--right correlation).} Let \(F\) be
the hole set after a finite number of layers started from full
occupancy. For bounded functions \(f\) and \(g\) that are increasing
under addition of holes and depend on finitely many sites in
\((-\infty,0)\) and \((0,\infty)\), respectively,

\[
\mathbb E[f(F)g(F)\mid0\notin F]
\le\mathbb E[f(F)\mid0\notin F]\,
   \mathbb E[g(F)\mid0\notin F].
\]

The same inequality holds with any site \(z\) in place of \(0\) after
translating the two sets of coordinates. In a finite model, the
statement allows arbitrary independent type-dependent probabilities
whenever the conditioning event has positive probability. In the
infinite model used here, the type means in a finite history are bounded
by \(\rho\nu_r\), including a final layer with type means
\(\theta\nu_r\) with \(0\le\theta\le\rho\).

\textbf{Proof.} The argument has three steps. Step 1 shows that
alternating leftmost/rightmost-path resampling is an ergodic chain with
the conditioned product law as its limit. Step 2 shows that this chain
moves monotonically in a left/right comparison relation. Step 3 applies
product association and passes to the infinite model. Connectedness of
the interval supports is used in three places: classifying each type as
left of, crossing, or right of a path; preserving the leftmost path
under a right update; and the common-update comparison in Step 2. At one
row (\(T=1\)) the statement is exact conditional independence, since a
mark that misses the origin lies wholly on one side.

\textbf{Step 1: conditional product law and resampling.} Work first with
a finite set \(\mathcal E\) of interval types in layers \(1,\ldots,T\).
A type \(e=(t,l,r)\) acts on the spatial interval \(I_e=[l,l+r-1]\) in
layer \(t\). Take a finite slab containing the backward cones of all
observed terminal sites, including \(0\), and prescribe full occupancy
on its initial layer. Paths and their catastrophe tests have the
convention of Section 2.2. For each type \(e\), let \(Y_e=1\) mean that
the disaster is absent; in the Poisson model this probability is
\(p_e=e^{-\rho\nu_r}\). These variables are independent; initially
assume that their parameters lie strictly between zero and one. Let
\(\Gamma\) be the event that an open path reaches terminal site 0, and
let \(\mu\) be the product law conditioned on \(\Gamma\).

Allowed paths have increments in \(\{0,1\}\). Their pointwise minimum
and maximum are allowed paths: both are nondecreasing with one-step
increments at most 1, and at each time they choose an open site of one
of the two original paths. Iterating over the finite collection of paths
gives its extreme elements. Thus each configuration in \(\Gamma\) has a
leftmost path \(L\) and a rightmost path \(R\) to 0. Relative to a path
\(\pi\), each interval type lies strictly to its left, intersects it, or
lies strictly to its right in the interval's row. Write \(I_e\) for the
interval of type \(e\). Write these three type sets as
\(\mathcal L_\pi\), \(\mathcal C_\pi\) and \(\mathcal R_\pi\).
Connectedness gives the useful implication

\[x>\pi(t),\quad x\in I_e\quad\Longrightarrow\quad
 e\in\mathcal C_\pi\ \hbox{or}\ e\in\mathcal R_\pi,\]

with the corresponding left-hand implication. An interval in
\(\mathcal C_\pi\) is absent whenever \(\pi\) is open.

A right update resamples all variables in \(\mathcal R_L\) from their
original independent laws. It preserves \(L\). Indeed, if an updated
open path \(p\) went strictly left of \(L\) in any row, then
\(\min(p,L)\) would be an open path everywhere at or left of \(L\). Its
sites are unaffected by the resampling, so it would have been open
before the update, contradicting leftmostness. Also, \(\{L=\pi\}\)
depends only on the variables in \(\mathcal L_\pi\cup\mathcal C_\pi\).
Any path extending left of \(\pi\) can be replaced by its minimum with
\(\pi\), so its existence can be tested using just these variables.
Conditional on these variables and \(L=\pi\), the variables in
\(\mathcal R_\pi\) therefore retain their product law. Resampling them
preserves \(\mu\). A left update resamples \(\mathcal L_R\); the
pointwise maximum argument preserves \(R\) and gives the same
invariance.

Alternating right and left updates gives a finite Markov chain with
invariant law \(\mu\). Each state can reach the all-1 configuration in
one complete right-then-left step with positive probability. For this
event, set every resampled absence variable to 1. Every allowed path to
0 lies at or left of the vertical path at 0. After the right step, an
interval hitting that vertical path either intersects the old \(L\) and
was already absent, or is strictly right of \(L\) and has just been
removed. The vertical path is consequently open and is the rightmost
path. The subsequent left step removes every type strictly left of it;
types intersecting it are absent and types to its right were resampled
in the first step. All types are now absent. Since \(\mu\) is invariant
and positive on every state of \(\Gamma\), all states are recurrent.
Their common access to the all-1 state makes the chain irreducible. Each
state has a positive self-loop probability, so the chain is aperiodic
and converges to \(\mu\).

\textbf{Step 2: comparison, common updates and coordinate monotonicity.}
Compare configurations in \(\Gamma\) by writing
\(\widehat\omega\preceq\omega\) when

\[\widehat L\le L,\quad\widehat R\le R\quad\hbox{rowwise},\]
\[\widehat Y_e\ge Y_e\quad(e\in\mathcal L_{\widehat L}),\qquad
\widehat Y_e\le Y_e\quad(e\in\mathcal R_R).\]

The remaining type variables are unrestricted. This is a comparison
relation between two configurations; no order on the unrestricted
coordinates is imposed. To define all random updates on a fixed product
space, draw independent Bernoulli variables \(\xi_{n,e}\) for every
update number \(n\) and every type \(e\in\mathcal E\), with
\(\Pr(\xi_{n,e}=1)=p_e\). At a right update, use \(\xi_{n,e}\) only for
\(e\in\mathcal R_L\); at a left update, use it only for
\(e\in\mathcal L_R\). Ignore the other entries of that row of the array.
Thus the set of entries used can depend on the current state, but the
underlying independent array is fixed in advance. In two chains driven
by a common array, any type resampled in both chains receives the same
value.

For a common right update, put \(\alpha=\widehat L\le L=\gamma\). The
two leftmost paths remain fixed. If \(p\) is open in updated
\(\widehat\omega\), then \(\max(p,\gamma)\) is open in updated
\(\omega\). At a row where \(p(t)>\gamma(t)\), an interval covering that
site either intersects \(\gamma\) and is absent, or lies strictly right
of \(\gamma\). In the latter case it lies right of both \(\alpha\) and
\(\gamma\) and has the same resampled variable in both configurations.
At every other row the maximum follows the open path \(\gamma\). Hence
\(\widehat R_{\rm new}\le R_{\rm new}\). Variables strictly left of
\(\alpha\) are untouched. Every type strictly right of \(R_{\rm new}\)
is right of \(\gamma\), so its variables were identically resampled.
These observations preserve all three comparison conditions.

For a common left update, put \(\alpha=\widehat R\le R=\gamma\). The two
rightmost paths remain fixed. If \(p\) is open in updated \(\omega\),
then \(\min(p,\alpha)\) is open in updated \(\widehat\omega\). At a row
where \(p(t)<\alpha(t)\), an interval covering that site either
intersects \(\alpha\) and is absent, or is strictly left of both
\(\alpha\) and \(\gamma\) and has a common resampled variable. At other
rows the minimum follows \(\alpha\). Thus
\(\widehat L_{\rm new}\le L_{\rm new}\). Every type strictly left of
\(\widehat L_{\rm new}\) is left of \(\alpha\) and was identically
resampled. Types strictly right of \(\gamma\) are untouched. The
comparison again persists.

Changing a single fresh right-update variable from 1 to 0, while keeping
the previous state and all other fresh variables fixed, produces a
configuration further left in this comparison. The leftmost path is
preserved, the rightmost path can only move left, and all changed
absence variables have decreased. Changing a single fresh left-update
variable from 0 to 1 likewise moves the configuration left: the
rightmost path is preserved, the leftmost path can only move left, and
the changed absence variable has increased. Common subsequent updates
preserve these comparisons. More explicitly, change one entry
\(\xi_{n,e}\) in a fixed finite array of updates. The two histories
agree through update \(n-1\), so their resampling sets at update \(n\)
are identical. If \(e\) is outside that set, the change has no effect.
If it is inside, the single-update comparison just proved applies.
Inducting over subsequent common updates proves the stated monotonicity
of the terminal configuration, even though their later resampling sets
can differ.

The comparison orders terminal reachability on each side of 0. If a path
to \(x<0\) is open in \(\omega\), its minimum with \(\widehat L\) ends
at \(x\) and is open in \(\widehat\omega\). At a site strictly left of
\(\widehat L\), a covering interval either intersects \(\widehat L\) and
is absent, or belongs to \(\mathcal L_{\widehat L}\), where the absence
variables satisfy the required inequality. Thus left reachability
increases as a configuration moves left. For \(x>0\), the maximum of a
path in \(\widehat\omega\) with \(R\) gives an open path in \(\omega\),
using \(\mathcal R_R\) in the same way. Right reachability therefore
decreases as a configuration moves left.

\textbf{Step 3: association and limits.} Start the chain at the
deterministic all-1 configuration. After any finite number of updates, a
left increasing hole function decreases with each left-update absence
variable and increases with each right-update absence variable. A right
increasing hole function has the opposite monotonicities. Replace every
right-update coordinate \(\xi_{n,e}\) by \(1-\xi_{n,e}\), including the
entries that a given trajectory ignores. In the resulting independent
ordered coordinates, the left function is decreasing and the right
function is increasing. The product association inequality therefore
gives nonpositive covariance. Convergence of the finite chain to \(\mu\)
proves the conditional inequality for the finite model.

For the infinite model, fix the time horizon \(T\) and the finitely many
terminal coordinates on which the functions depend. Their backward cones
contain finitely many sites. Retain types of length at most \(K\) that
intersect these cones; only finitely many types remain. The total mean
of omitted types hitting the cones is bounded by

\[C\rho T\sum_{r>K}\nu_r(r+C)\longrightarrow0,\]

for a finite constant \(C\) depending on the cones, by \(S_1<\infty\).
One may take \(C\) to be the width of the union of the cones, at most
\(w+T\) for observation sites and the conditioning origin in a window of
width \(w\), since a type of length \(r\) meets the window for at most
\(r+C\) anchors in each of the \(T\) rows. Under the common Poisson
coupling, the truncated and full fields therefore agree on the
observations with probability tending to one. The conditioning event has
probability at least that of the open vertical path,
\(e^{-\rho TS_1}>0\), uniformly in the cutoff. Expectations of the
bounded side functions and their product, and the conditioning
probabilities, converge. Dividing by the conditioning probabilities
passes the conditional inequality to the limit. Deterministic absence
variables follow by parameter limits whenever the conditioning event has
positive probability. Every step permits type-dependent parameters,
including the final interpolation row. \(\square\)

Connected interval supports make the extremal-path resampling strategy
of {[}2{]} applicable here. For a disconnected error closing
\(\{-1,1\}\) with probability \(1/2\) while leaving 0 open, the two
side-hole indicators have joint probability \(1/2\) and product of
marginals \(1/4\). The conclusion is therefore false for arbitrary
spatially correlated row errors.

\subsubsection{3.3. Full interval insertion and phase
selection}\label{full-interval-insertion-and-phase-selection}

\textbf{Lemma 3.3 (full insertion count).} Let \(F\) be a
translation-invariant random subset of \(\mathbb Z\), interpreted as the
holes. Inserting an interval means replacing \(F\) by \(F\cup[0,r-1]\).
Define the run lengths

\[
L_z=\sup\{k\in\mathbb Z_{\ge0}:[z-k,z-1]\subseteq F\},\qquad
R_a=\sup\{k\in\mathbb Z_{\ge0}:[a,a+k-1]\subseteq F\},
\]

with values in \(\mathbb Z_{\ge0}\cup\{\infty\}\). The empty-interval
convention makes \(k=0\) admissible. In particular, \(L_z\) counts holes
immediately left of \(z\), and \(R_r\) counts holes starting at \(r\).
Here \(z\notin F\) means that \(z\) is open. Each summand below is
defined to be zero when \(z\in F\), including configurations with
infinite closed runs. The number of newly closed, nonempty finite
intervals is

\[\Delta_r(F)=\sum_{z=0}^{r-1}\mathbf{1}_{\{z\notin F\}}(L_z+1)(r-z+R_r). \tag{10}\]

A newly closed interval is a nonempty finite interval contained in
\(F\cup[0,r-1]\) but not in \(F\). It has a unique leftmost site \(z\)
that was previously open; this site belongs to \([0,r-1]\). Its left
endpoint has \(L_z+1\) choices and its right endpoint has \(r-z+R_r\)
choices. This decomposition counts each newly closed interval exactly
once. Write \(\Delta_{r,j}(F)\) for the number of newly closed intervals
of length \(j\), and \(\Delta_{r,\le M}(F)=\sum_{j=1}^M\Delta_{r,j}(F)\)
for the count up to length \(M\).

Set \(u_F=\Pr(0\notin F)>0\), \(\beta_F=1-u_F\), \(h_0(F)=1\) and
\(h_k(F)=\Pr([0,k-1]\subseteq F)\) for \(k\ge1\). Let
\(\zeta=\lim_{k\to\infty}h_k(F)\). Assume that the conditional
inequality of Lemma 3.2 holds for \(F\). For \(k\ge1\), translation
invariance gives

\[
\Pr(z\notin F,L_z\ge k)=h_k(F)-h_{k+1}(F).
\]

Summing this identity, with truncation before passage to the limit,
gives

\[\mathbb E[\mathbf{1}_{\{z\notin F\}}(L_z+1)]=u_F+\beta_F-\zeta\le1.\]

For \(m=r-z\), let \(w\) be the last open site in \([z,r-1]\). For each
\(b\ge1\), the event \(\{z\notin F,[r,r+b-1]\subset F\}\) implies that
\(w\) is open and \([w+1,r+b-1]\) is closed. Dropping the other
restrictions gives

\[\Pr(z\notin F,R_r\ge b)\le\sum_{w=z}^{r-1}
\bigl(h_{r+b-w-1}(F)-h_{r+b-w}(F)\bigr).\]

Sum over \(b\ge1\). For each \(w\), the telescoping sum is
\(h_{r-w}(F)-\zeta\le\beta_F-\zeta\). There are \(m\) possible sites
\(w\), so

\[\mathbb E[\mathbf{1}_{\{z\notin F\}}R_r]\le m\beta_F,\qquad
\mathbb E[\mathbf{1}_{\{z\notin F\}}(m+R_r)]\le m.\]

Conditional on \(z\notin F\), the variables \(L_z+1\) and \(m+R_r\) are
increasing functions of holes strictly to the left and right of \(z\).
Apply Lemma 3.2 to \(\min\{L_z,n\}+1\) and \(m+\min\{R_r,n\}\), which
are bounded functions of finitely many sites, and then let
\(n\to\infty\) by monotone convergence:

\[\mathbb E[\mathbf1_{\{z\notin F\}}(L_z+1)(m+R_r)]
\le\frac{\mathbb E[\mathbf1_{\{z\notin F\}}(L_z+1)]
\mathbb E[\mathbf1_{\{z\notin F\}}(m+R_r)]}{u_F}
\le\frac m{u_F}.\]

Summing over the first old open point \(z\) gives

\[\mathbb E\Delta_r(F)\le V(r)/u_F. \tag{11}\]

\textbf{Proof of Proposition 3.1.} For each anchor and size, take a
Poisson process in the parameter \(\theta\ge0\) with rate \(\nu_r\),
independently over types and independently of the first \(t\)
catastrophe layers. Let \(D^{(\theta)}\) be the union of intervals with
at least one mark by parameter time \(\theta\). Thus these fresh
catastrophe sets increase with \(\theta\). The last-layer interpolation
field is

\[F_{t,\theta}=E(H_t)\cup D^{(\theta)},\qquad 0\le\theta\le\rho,\]

where the first \(t\) rows have intensities \(\rho\nu_r\) and the last
row has intensities \(\theta\nu_r\). It is exactly a finite-history
process of Lemma 3.2 with non-identical type parameters; its open
density is at least \(u_{t+1}\ge e^{-\rho(t+1)S_1}>0\), using the
disaster-free vertical path.

Work first on the infinite integer line with only lengths
\(2\le r\le K\) retained. Write \(H_t^{(K)}\) for that truncated process
and \(F_{t,\theta}^{(K)}=E(H_t^{(K)})\cup D^{(\theta,K)}\) for its
interpolation, where \(D^{(\theta,K)}\) retains the same sizes. The law
remains translation invariant on the full integer line. The density
\(u_{t+1}\) in the bound below refers to the untruncated process. Each
fixed finite observation and its derivative depend on finitely many
types in a backward cone. Write \(h_{j,t}=\Pr([0,j-1]\subset H_t)\).
Define \(\phi_M(F,x)=\sum_{j=1}^M\mathbf{1}_{\{[x,x+j-1]\subset F\}}\).
For a finite family of Poisson variables with means \(\theta\nu_r\),
differentiating its product law gives the insertion formula: the
derivative of a bounded functional is the sum, over types, of its
expected change when one extra mark of that type is added, weighted by
\(\nu_r\). Here only finitely many types affect \(\phi_M\) when lengths
are bounded. To identify the sum over anchors, fix \(r\) and let
\(C_{l,x,j}(F)\) be the indicator that inserting \([l,l+r-1]\) newly
closes \([x,x+j-1]\). Translation invariance gives
\(\mathbb EC_{l,0,j}=\mathbb EC_{0,-l,j}\). Summing over \(l\) converts
the insertion effect at the fixed observation window to the number of
newly closed windows caused by an insertion at anchor \(0\). Hence
Poisson differentiation and translation invariance give

\[\frac{d}{d\theta}\mathbb E\phi_M(F_{t,\theta}^{(K)},0)
=\sum_{r=2}^K\nu_r\,\mathbb E\Delta_{r,\le M}(F_{t,\theta}^{(K)})
\le A_*/u_{t+1}. \tag{12}\]

Here \(\Delta_{r,\le M}\) counts new intervals of length at most \(M\).
The upper bound is independent of \(K\): the truncated sum of
\(\nu_rV(r)\) is at most \(A_*\), and the truncated process has open
density at least the full-process value \(u_{t+1}\). Integrate over
\(\theta\) and pass to \(K\to\infty\) for each fixed \(M\). The
omitted-type estimate from Lemma 3.2 gives local convergence, uniformly
in \(0\le\theta\le\rho\); the integrated bound is uniform. Erosion sends
the closure probability of a \(j\)-interval to \(h_{j+1,t}\), so the
resulting finite-\(M\) inequality is

\[
\sum_{j=1}^M h_{j,t+1}\le\sum_{j=1}^M h_{j+1,t}+c/u_{t+1}.
\]

Define \(\Phi_t=\sum_{j\ge1}h_{j,t}\). Since \(\Phi_0=0\), induction and
monotone convergence in the two nonnegative sums show that
\(\Phi_t<\infty\) at each finite \(t\). Only after obtaining this
finiteness do we subtract the two potentials. It follows that

\[\Phi_{t+1}-\Phi_t\le c/u_{t+1}-\beta_t. \tag{13}\]

Adding past rows makes the hole marginals larger, so \(\beta_t\) is
nondecreasing. A single new row gives \(\beta_{t+1}\le\beta_t+q\) with
\(q=1-e^{-\rho S_1}\le c\). Independent time-block concatenation gives
\(u_{a+b}\ge u_a u_b\): choose, by a fixed rule using only the last
\(a\) rows, an open path to 0 and its initial site \(z\) when one
exists. The first \(b\) rows reach that site with probability \(u_b\),
independently. The shared boundary row is checked by the first block
only. Thus \(\beta_{a+b}\le\beta_a+\beta_b\).

Sum \(\beta_T\le\beta_t+\beta_{T-t}\) over \(1\le t\le T-1\). Next sum
(13) over \(t=0,\ldots,T-1\), use \(\Phi_0=0\), \(\Phi_T\ge0\) and
\(u_{t+1}\ge u_T\). These two sums give

\[\frac{T-1}{2}\beta_T\le\sum_{t<T}\beta_t\le Tc/u_T,
\qquad \beta_T(1-\beta_T)\le\frac{2T}{T-1}c\le4c\quad(T\ge2). \tag{14}\]

Since \(\beta_1=1-e^{-\rho S_1}\le c<1/2\), a first crossing time \(T\)
of \(1/2\) must satisfy \(T\ge2\). At such a time,
\(1/2\le\beta_T\le1/2+c\). Its product with \(1-\beta_T\) is at least
\(1/4-c^2\ge255/1024>1/8\ge4c\), contradicting (14). Hence the crossing
never occurs. Taking \(T\to\infty\) in the sharper version of (14) gives
\(\beta(1-\beta)\le2c\) on the small branch, proving (9). This
first-crossing argument gives the sufficient constant \(1/32\), without
optimization. \(\square\)

Lemma 2.2 gives positive survival from one prescribed root whenever
\(\rho A_*\le1/32\). The construction establishes the positive phase
through finite-history estimates.

\subsection{4. Proof of the cube
criterion}\label{proof-of-the-cube-criterion}

\subsubsection{4.1. Extinction from envelope-covering
catastrophes}\label{extinction-from-envelope-covering-catastrophes}

Let \(B\) be a nonempty finite seed and let
\(w_0=1+\max_i(\max_{x\in B}x_i-\min_{x\in B}x_i)\) be the largest
number of lattice sites in a coordinate projection of its smallest
axis-aligned enclosing box. Put \(K=\max_{g\in G}\|g\|_\infty\ge1\),
where \(\|x\|_\infty=\max_i|x_i|\). At time \(t\), every possible
descendant lies in the deterministic box obtained by extending each
coordinate interval by \(Kt\) sites on both sides. Each side therefore
contains at most \(w_0+2Kt\) lattice sites. Writing
\((v)_+=\max\{v,0\}\), the number of anchors of side-\(r\) cubes that
contain this box is at least

\[n_{t,r}=(r-w_0-2Kt+1)_+^d.\]

The corresponding Poisson mean in row \(t\) is

\[\lambda_t\ge\rho\sum_r\nu_r n_{t,r}.\tag{15}\]

For all sufficiently large \(r\), there are a positive constant times
\(r\) integer times \(t\ge1\) with \(w_0+2Kt\le r/2\). At each such
time, \(n_{t,r}\ge(r/2)^d\). Hence

\[\sum_{t\ge1}\lambda_t\ge C_{d,K,w_0}\rho\sum_{r\ge r_0}r^{d+1}\nu_r.\]

If \(S_{d+1}=\infty\), this sum diverges. The covering events use
independent catastrophe rows, so the probability that no covering mark
ever occurs is \(\exp(-\sum_t\lambda_t)=0\). The first such mark removes
every possible descendant. This proves almost-sure extinction from each
finite seed at every positive intensity.

\subsubsection{4.2. Sufficiency by a coordinate
restriction}\label{sufficiency-by-a-coordinate-restriction}

Choose a seed site \(x\) and retain only paths on the coordinate line
\(L_x=x+\mathbb Ze_1\), with increments \(0,e_1\). For fixed
longitudinal anchor and side \(r\), precisely \(r^{d-1}\) transverse
anchors yield cubes intersecting this line: for each coordinate
\(i=2,\ldots,d\), the anchor lies in \(\{x_i-r+1,\ldots,x_i\}\). Their
projections give the same length-\(r\) interval. Summing these
independent Poisson types gives an interval model with

\[\widetilde\nu_r=r^{d-1}\nu_r,\qquad
\widetilde S_1=S_d,\quad \widetilde S_2=S_{d+1},\quad
\widetilde A_*=(S_d+S_{d+1})/2.\tag{16}\]

For distinct projected time-anchor-size types, the source type sets are
disjoint; the projected types are therefore independent. Proposition 3.1
and Lemma 2.2 show survival of this restricted process when
\(\rho\widetilde A_*\le1/32\). The unrestricted process contains it
under the same catastrophe field. This proves sufficiency and the lower
bound in (5).

\subsubsection{4.3. Upper bound and finite
seeds}\label{upper-bound-and-finite-seeds}

A fixed increment path through \(t\) tested rows avoids the catastrophe
at its tested site with probability \(e^{-\rho S_dt}\). There are at
most \(|G|^t\) such paths from one root, so

\[s_t^G(\rho)\le\bigl(|G|e^{-\rho S_d}\bigr)^t.\tag{17}\]

For \(\rho>\log|G|/S_d\), the right side tends to zero. Since the
survival events decrease, their limiting probability is zero, proving
the upper bound; no conclusion at equality is needed for this bound on
the supremum. The process is additive in its initial set: at each finite
time the descendants of a finite union are the union of the descendants
of its individual sites. If every single-site process dies almost
surely, the extinction times of finitely many such processes have an
almost surely finite maximum. Conversely, survival from one site implies
survival from any finite seed containing that site. This completes
Theorem 2.1. By Lemma 2.2, the bulk and finite-seed positivity sets and
critical intensities coincide.

The criterion applies to bidirectional and other finite recovery rules
containing \(0,e_1\). Their numerical upper bounds depend on \(|G|\);
their existence boundary is the same moment condition.

\subsection{5. Stationary density in one
dimension}\label{stationary-density-in-one-dimension}

Return to \(d=1\), \(G=\{0,1\}\), and assume \(S_2<\infty\). Use the
observation-time field \(H^*=H_0^*\) of Section 2.3 and
\(\beta,u,A_*,c\) as in Section 3. Set \(h_j=\Pr([0,j-1]\subset H^*)\),
\(h_0=1\). The local flux identity below yields a quadratic refinement
of the stationary density.

\textbf{Proposition 5.1 (quadratic density response).} For a fixed
nonzero measure \(\nu\) with \(S_2<\infty\),

\[\beta=c+\tfrac12c^2+o(c^2)\qquad(\rho\downarrow0),\qquad c=\rho A_*.\tag{18}\]

The expansion holds for each fixed measure under the stated
second-moment condition.

\subsubsection{5.1. A local flux identity}\label{a-local-flux-identity}

\textbf{Lemma 5.2.} At every intensity for which \(u>0\), let
\(D^{(\theta)}\) be a fresh catastrophe row independent of \(H^*\),
coupled increasingly for \(0\le\theta\le\rho\), and put
\(F_\theta=E(H^*)\cup D^{(\theta)}\). Then

\[h_j-h_{j+1}=\int_0^\rho\sum_r\nu_r\mathbb E\Delta_{r,j}(F_\theta)\,d\theta,\qquad j\ge1,\tag{19}\]

Here \(\Delta_{r,j}\) is the count defined in Lemma 3.3 for insertion at
anchor \(0\). For a general hole field \(F\), we write
\(h_j(F)=\Pr([0,j-1]\subseteq F)\) and \(u_F=\Pr(0\notin F)\). Moreover,

\[\beta=\int_0^\rho\sum_r\nu_r\mathbb E\Delta_r(F_\theta)\,d\theta,
\qquad c\le\beta\le\frac c{u}.\tag{20}\]

\textbf{Proof.} Group the Poisson environment by spatial anchor:
\(\mathcal X_l=(N_{t,l,r})_{t\le0,r\ge2}\) for \(l\in\mathbb Z\). These
columns are independent and identically distributed. The construction of
\(H^*\) is a measurable function of these columns and commutes with
spatial translation. The shift of an i.i.d. sequence is ergodic, and a
translation-equivariant function preserves ergodicity; hence \(H^*\) is
spatially ergodic. When \(u>0\), the spatial ergodic theorem gives
open-site density \(u\) in each direction almost surely. Thus open sites
occur arbitrarily far to the left and right. In particular all closed
runs are finite almost surely, and \(h_j\to0\) by continuity of
probability for decreasing events. Since \(F_\theta\subset F_\rho\) and
\(F_\rho\) has the law of \(H^*\), the same properties hold for the
interpolation fields; their open densities satisfy \(u_\theta\ge u\).

For fixed \(j\), an inserted length-\(r\) interval affects at most
\(r+j-1\) windows. This is integrable against \(\nu\) under
\(S_1<\infty\). Poisson differentiation in finite histories and finite
length cutoffs therefore passes to the stationary local insertion
difference by dominated convergence. The integrable window bound
controls the insertion differences uniformly. At zero last-row intensity
the closure probability is \(h_{j+1}\); at intensity \(\rho\) it is
\(h_j\). This proves (19). For bounded side functions, conditional
correlation passes from finite histories and size cutoffs to
\(F_\theta\) by local convergence; the conditioning probabilities are at
least \(u>0\). For the run functions used below, first make this passage
with their finite-coordinate truncations, and only then remove those
truncations by monotone convergence.

For any such interpolation field \(F\), inclusion in \(F_\rho\) implies
\(h_k(F)\to0\). The boundary-tail calculation of Lemma 3.3, now with
\(\zeta=0\), gives \(\mathbb E[\mathbf1_{\{z\notin F\}}(L_z+1)]=1\).
Lemma 3.3 consequently yields

\[\mathbb E\Delta_r(F)=V(r)+\sum_{z=0}^{r-1}\mathbb E[\mathbf1_{\{z\notin F\}}(L_z+1)R_r]\ge V(r).\]

Sum (19) over \(j\) by Tonelli. Its left side telescopes to \(\beta\),
and the nonnegative insertion counts sum to \(\Delta_r\). This gives the
identity and lower bound in (20). Lemma 3.3 gives
\(\mathbb E\Delta_r(F_\theta)\le V(r)/u_\theta\le V(r)/u\), proving the
upper bound. The insertion decomposition gives the lower bound directly.
\(\square\)

\subsubsection{5.2. The quadratic
coefficient}\label{the-quadratic-coefficient}

\textbf{Proof of Proposition 5.1.} Proposition 3.1 gives
\(\beta=O(\rho)\) and \(u\to1\). Lemma 5.2 then implies
\(\beta/\rho\to A_*\). Put

\[b_i=\sum_r\nu_r(r-i)_+,\qquad a_j=\sum_{i\ge j-1}b_i\quad(j\ge1),\qquad a_1=\sum_{i\ge0}b_i=A_*.\]

For \(0\le s\le1\), write \(F_s=E(H^*)\cup D^{(s\rho)}\). Its
finite-window hole probabilities vanish uniformly in \(s\) because
\(F_s\subset F_1\) and \(\beta=O(\rho)\). For fixed \(r,j\), an
insertion at anchor 0 can affect only length-\(j\) windows whose left
endpoints are in \([-j+1,r-1]\), so \(\Delta_{r,j}\) depends on finitely
many sites and is at most \(r+j-1\). Consequently
\(\mathbb E\Delta_{r,j}(F_s)\to(r-j+1)_+\) uniformly in \(s\). The bound
\(r+j-1\) in (19) gives \(q_j/\rho\to b_{j-1}\), where
\(q_j=h_j-h_{j+1}\). Also

\[\sum_{j\ge1}\frac{q_j}{\rho}=\frac\beta\rho\to A_*=\sum_{j\ge1}b_{j-1}.\]

For clarity, write \(x_j^{(\rho)}=q_j/\rho\) and \(x_j=b_{j-1}\). For
each finite \(J\), the first \(J\) entries converge. Also
\(\sum_jx_j^{(\rho)}\to\sum_jx_j=A_*\). Given \(\varepsilon>0\), choose
\(J\) with \(\sum_{j>J}x_j<\varepsilon\); the convergence of the total
mass and of the first \(J\) entries then bounds
\(\sum_{j>J}x_j^{(\rho)}\) by \(2\varepsilon\) for small \(\rho\). This
proves \(\sum_j|x_j^{(\rho)}-x_j|\to0\). Since \(h_j=\sum_{k\ge j}q_k\),
the same conclusion gives the required tail limits. Summing the tails
and using (19) up to intensity \(s\rho\) gives

\[\frac{h_j}{\rho}\to a_j,\qquad
\frac{h_j(F_s)}\rho\to a_{j+1}+s b_{j-1},\tag{21}\]

for each fixed \(j\), with the second convergence uniform in \(s\).

Fix an insertion length \(r\) and \(z\in[0,r-1]\). For a field
\(F=F_s\), use the run length \(R_a\) from Lemma 3.3, and put
\(T_{z,r}=\mathbb E[\mathbf1_{\{z\notin F\}}R_r]\) and \(m=r-z\).
Partition by the last old open site \(w\in[z,r-1]\), using

\[J_{w,r}=\mathbf1_{\{w\notin F\}}(R_{w+1}-(r-w-1))_+.\]

Put \(m_w=r-w\ge1\). For \(b\ge1\),

\[
\Pr(w\notin F,R_{w+1}\ge m_w-1+b)
=h_{m_w-1+b}(F)-h_{m_w+b}(F).
\]

The nonnegative tail sum telescopes to \(\mathbb EJ_{w,r}=h_{m_w}(F)\)
because \(h_j(F)\to0\). The exact decomposition is
\(\mathbf1_{\{z\notin F\}}R_r=\sum_{w=z}^{r-1}\mathbf1_{\{z\notin F\}}J_{w,r}\).
For \(w>z\), condition on \(w\notin F\) and use Lemma 3.2 to bound the
omitted term by

\[\mathbb E[\mathbf1_{\{z\in F\}}J_{w,r}]
\le\frac{\beta_F h_{r-w}(F)}{u_F}\le\frac{\beta_F^2}{u_F}.\]

Hence \(0\le\sum_{j=1}^m h_j(F)-T_{z,r}\le(m-1)\beta_F^2/u_F\).
Conditional correlation at \(z\), together with
\(\mathbb E[\mathbf1_{\{z\notin F\}}L_z]=\beta_F\), also gives
\(\mathbb E[\mathbf1_{\{z\notin F\}}L_zR_r]\le m\beta_F^2/u_F\).
Substitute these estimates into (10): for fixed \(r\),

\[\mathbb E\Delta_r(F_s)-V(r)=\sum_{j=1}^r(r-j+1)h_j(F_s)+O_r(\beta^2/u).\]

Integration over \(r\) uses the separate upper and lower insertion
bounds, which give

\[0\le\frac{\mathbb E\Delta_r(F_s)-V(r)}\rho
\le V(r)\frac\beta{\rho u}\le C_\nu V(r)\tag{22}\]

for all sufficiently small \(\rho\), uniformly in \(s\). The final bound
is integrable against \(\nu\) by \(S_2<\infty\). Dominated convergence
in (20), using (21), now gives

\[\lim_{\rho\downarrow0}\frac{\beta-\rho A_*}{\rho^2}
=\sum_{i\ge0}b_i\left(\sum_{k>i}b_k+\frac12b_i\right)
=\frac12 A_*^2.
\]

To see the first equality, use
\(\sum_r\nu_r\sum_{j=1}^r(r-j+1)f_j=\sum_{i\ge0}b_if_{i+1}\) for
nonnegative \(f_j\), and insert the limits (21), integrated over
\(s\in[0,1]\). For the second equality, all series are nonnegative and
\(\sum_i b_i=A_*<\infty\), so

\[
\sum_{i<k}b_ib_k+\frac12\sum_i b_i^2
=\frac12\Bigl(\sum_i b_i\Bigr)^2.
\]

This proves (18). \(\square\)

\subsubsection{5.3. Comparison with separately eroded
events}\label{comparison-with-separately-eroded-events}

Use the two-sided environment and observe at time \(0\). A catastrophe
at time \(-j\) has age \(j\ge0\). Erode each of its intervals
separately, without first merging it with other intervals. Since
\(E^j([l,l+r-1])=[l+j,l+r-1]\) for \(0\le j<r\) and is empty for
\(j\ge r\), define its surviving-shadow union by

\[
K^*=\bigcup_{j\ge0}\ \bigcup_{\substack{l\in\mathbb Z,\ r\ge2:N_{-j,l,r}\ge1}} E^j([l,l+r-1]).
\]

For fixed age \(j\) and size \(r>j\), exactly \(r-j\) anchors yield a
residual interval containing \(0\). The total intensity of residual
shadows hitting a site is therefore

\[\rho\sum_r\nu_r\sum_{j=0}^{r-1}(r-j)=c.\]

The Poisson void calculation gives \(\Pr(0\notin K^*)=e^{-c}\) {[}9{]}.
Since \(E\) of a union contains the union of the individual erosions,
\(K^*\subset H^*\) under the common construction.

\textbf{Corollary 5.3 (density excess).} Under \(0<S_1\) and
\(S_2<\infty\),

\[\Gamma(\rho):=\Pr(0\in H^*\setminus K^*)=\beta-1+e^{-c}
\ge\min\{c,1\}-1+e^{-c}>0\quad(\rho>0).\tag{23}\]

For the fixed measure, \(\Gamma(\rho)=c^2+o(c^2)\) as
\(\rho\downarrow0\).

\textbf{Proof.} If \(u>0\), Lemma 5.2 gives \(\beta\ge c\); if \(u=0\),
then \(\beta=1\). Thus \(\beta\ge\min\{c,1\}\). Strict positivity
follows from \(e^{-c}>1-c\) for \(0<c<1\) and from \(e^{-c}>0\) for
\(c\ge1\). Finally subtract \(1-e^{-c}=c-c^2/2+o(c^2)\) from (18).
\(\square\)

The same argument shows that \(c\ge1\) forces \(u=0\), so Lemma 2.2
gives the additional one-dimensional bound \(\rho_c^{\{0,1\}}\le1/A_*\).
Since \(S_2\ge2S_1\) for sizes \(r\ge2\), one has \(A_*\ge\tfrac32S_1\),
so \(1/A_*\le\tfrac{2}{3S_1}<\log2/S_1\): in dimension one this bound is
always sharper than the path-count bound in (5) for \(|G|=2\). The bound
and density expansion hold for the one-sided rule.

\subsection{6. Uniformly fat catastrophe
shapes}\label{uniformly-fat-catastrophe-shapes}

The cube result extends by comparison. Let each supported shape
\(\mathcal B_r\subset\mathbb Z^d\) be finite and nonempty. Assume that,
for every sufficiently large \(r\), it contains a translated cube of
side at least \(ar\) and is contained in a translated cube of side at
most \(\kappa r\), where \(a,\kappa>0\). The finitely many shapes
\(\mathcal B_r\) at sizes below the threshold have finite diameters, so
the outer bound extends to all sizes by enlarging \(\kappa\). Choose the
outer constant \(\kappa\) once and for all large enough that, for every
supported size \(r\), an integer side length \(b_r\ge2\) and a
translation vector \(v_r\) satisfy
\(\mathcal B_r\subseteq v_r+\{0,\ldots,b_r-1\}^d\) and
\(b_r\le\kappa r\). All occurrences of \(\kappa\) in the quantitative
bound below refer to this uniform choice, including the finitely many
small-size exceptions. A mark with anchor \(l\) empties
\(l+\mathcal B_r\). For every \(t\in\mathbb Z\), \(l\in\mathbb Z^d\) and
\(r\ge2\), the mark counts are independent Poisson variables with means
\(\rho\nu_r\); the chain has the update and initial-layer convention of
Section 2.2. Write \(\Lambda=\sum_r|\mathcal B_r|\nu_r\) and assume
\(0<S_d<\infty\).

\textbf{Proposition 6.1 (shape comparison).} For every finite \(G\)
containing \(0,e_1\), the shape model has a positive survival threshold
if and only if \(S_{d+1}<\infty\). If \(S_{d+1}<\infty\), a sufficient
range is

\[\rho\frac{\kappa^d S_d+\kappa^{d+1}S_{d+1}}2\le\frac1{32},\qquad
\rho_c^G\le\frac{\log|G|}{\Lambda}.\tag{24}\]

Let \(\theta_{\mathcal B}^G\) denote the upper stationary density of the
shape process. If additionally \(-\mathcal B_r\) is a translate of
\(\mathcal B_r\) for each supported size, then the same-law reversal
identity is \(\theta_{\mathcal B}^G=e^{-\rho\Lambda}s_\infty^G\), with
\(s_\infty^G\) here computed for that shape process.

\textbf{Proof.} Use the integer outer cube sides \(b_r\) and the uniform
constant \(\kappa\) fixed before the proposition. Replace each marked
shape by its chosen outer cube at the corresponding translated anchor.
The anchor shift is deterministic for each size and preserves the
independent mark law. The enlarged field is more destructive. Its
projection onto a coordinate line has weights obtained by adding
\(b_r^{d-1}\nu_r\) to length \(b_r\). Therefore its first two moments
are bounded by \(\kappa^dS_d\) and \(\kappa^{d+1}S_{d+1}\). The
one-dimensional result proves the sufficient range in (24).

For necessity, use a fixed inner cube of side \(a_r\ge ar\) inside each
sufficiently large shape. At row \(t\), at least \((a_r-w_0-2Kt+1)_+^d\)
translations of that inner cube cover the deterministic descendant
envelope. Summing over \(t\) gives a lower bound proportional to
\(r^{d+1}\). A divergent \(S_{d+1}\) therefore gives the independent-row
covering argument of Section 4.1.

The per-site hitting mean is \(\rho\Lambda\), which is finite by the
outer bound and positive because the supported shapes are nonempty. The
path count gives the upper bound in (24). Write
\(\theta_{\mathcal B}^G=\Pr(0\in A_0^{*,G})\) for the upper stationary
density of the shape process, constructed as in Section 2.3. Under the
additional reflection condition, reflection permutes the translated mark
types at each size. The proof of Lemma 2.2 applies with terminal no-hit
probability \(e^{-\rho\Lambda}\). \(\square\)

\subsection{7. Concluding remarks}\label{concluding-remarks}

The moment criterion gives the exact boundary between a
positive-intensity survival phase and extinction at every positive
intensity. A bounded law and a borderline heavy-tailed law can produce
the same one-site exposure and opposite survival outcomes. The proof
obtains the dimensional boundary from a one-dimensional positive phase,
coordinate restriction and envelope covering.

The one-dimensional analysis also determines the quadratic response of
the stationary hole density. An integrable insertion bound controls the
expansion under the same finite second moment as the positive-phase
theorem. The resulting flux formula gives a strictly positive density
excess over independently eroded events.

Connected interval supports enable the left/right resampling argument,
and independent time rows drive the covering argument. Extending the
criterion to temporally dependent environments or shapes with different
diameter and volume scales requires corresponding correlation and
covering estimates. A further question is the quantitative behaviour
near the critical intensity.

\subsection{Statements and
Declarations}\label{statements-and-declarations}

\textbf{Funding.} The author received no specific funding for this
research.

\textbf{Competing interests.} The author is employed by a public fund
management institution in China. This research was conducted
independently and does not represent the views of the author's employer,
any fund, or any client. The study did not use non-public employer or
client information and does not constitute investment advice.

\textbf{Data availability.} This article is analytical and reports no
empirical dataset. The companion archive contains the finite diagnostics
and their exact inputs and outputs.

\textbf{Code availability.} A companion Python script implements exact
finite checks of the conditional-correlation examples, the
interval-insertion count and the coefficient identities. Its inputs,
configurations and outputs are supplied with the manuscript.

\textbf{Author contributions.} HUANG Man: conceptualization,
methodology, formal analysis, investigation, writing, and project
administration. AI assistance is disclosed below; no AI system is an
author.

\textbf{Publication status.} This is the first public preprint version.
It has not undergone journal peer review.

\textbf{Declaration of generative AI and AI-assisted technologies in the
writing process.} OpenAI GPT-6.1 Sol and xAI Grok 4.7 were used in
preparing this work, including literature synthesis, development of
theoretical arguments, expansion of propositions into manuscript drafts,
and language revision. This working revision also used AI assistance to
clarify definitions and examine proof steps. The companion archive
documents the finite checks actually performed. Those checks cover the
listed finite configurations and coefficient identities. The author is
responsible for the manuscript. Completion of an author-performed
line-by-line verification is not asserted in this revision. No AI system
is listed as an author.

\textbf{Repository provenance and human understanding.} The text was primarily generated by AI and then adjusted by the author. The author reports independently understanding some arguments, but not having mastered the full argument. Preparation of this repository package and metadata also used AI assistance. No independent human expert verification of the full proof is asserted.

\subsection{References}\label{references}

{[}1{]} François Baccelli; Sergey Foss. Poisson Hail on a Hot Ground.
Journal of Applied Probability 48A, 343--366 (2011).
\url{https://doi.org/10.1239/jap/1318940476}.

{[}2{]} J. van den Berg; O. Häggström; J. Kahn. Proof of a conjecture of
N. Konno for the 1D contact process. IMS Lecture Notes--Monograph Series
48, 16--23 (2006). \url{https://doi.org/10.1214/074921706000000031}.

{[}3{]} Sergey Foss; Takis Konstantopoulos; Thomas Mountford. Power Law
Condition for Stability of Poisson Hail. Journal of Theoretical
Probability 31(2), 684--704 (2018).
\url{https://doi.org/10.1007/s10959-016-0723-3}.

{[}4{]} Péter Gács; Ilkka Törmä. Stable Multi-Level Monotonic Eroders.
Theory of Computing Systems 66, 322--353 (2022).
\url{https://doi.org/10.1007/s00224-021-10061-w}.

{[}5{]} Ivailo Hartarsky. Bootstrap Percolation, Probabilistic Cellular
Automata and Sharpness. Journal of Statistical Physics 187(3), Article
21 (2022). \url{https://doi.org/10.1007/s10955-022-02922-6}.

{[}6{]} Ivailo Hartarsky; Fabio Lucio Toninelli. Kinetically constrained
models out of equilibrium. Probability and Mathematical Physics 5(2),
461-489 (2024). \url{https://doi.org/10.2140/pmp.2024.5.461}.

{[}7{]} Marcelo Hilário; Marcos Sá; Remy Sanchis; Augusto Teixeira.
Percolation on stretched lattices: a static renormalization approach.
Probability Theory and Related Fields 195(1--2), 451--496 (2026).
\url{https://doi.org/10.1007/s00440-026-01470-4}.

{[}8{]} Nicolas Lanchier. Contact Process with Destruction of Cubes and
Hyperplanes: Forest Fires Versus Tornadoes. Journal of Applied
Probability 48(2), 352--365 (2011).
\url{https://doi.org/10.1239/jap/1308662632}.

{[}9{]} Georges Matheron. Éléments pour une théorie des milieux poreux.
Masson et Cie, Paris (1967). Chapter III, §8, pp.~46--49.
\url{https://cg.minesparis.psl.eu/bibliotheque/public/MATHERON_Ouvrage_00101.pdf}.

{[}10{]} Thomas Mountford; Zhe Wang. Stable systems with power law
conditions for Poisson hail. Advances in Applied Probability 56(1),
315--353 (2024). \url{https://doi.org/10.1017/apr.2023.23}.

{[}11{]} Jan M. Swart; Réka Szabó; Cristina Toninelli. Peierls Bounds
from Toom Contours. Journal of Theoretical Probability 39(3), Article 45
(2026). \url{https://doi.org/10.1007/s10959-026-01508-2}.

{[}12{]} A. L. Toom. Nonergodic multidimensional systems of automata.
Problems of Information Transmission 10(3), 239--246 (1974).
\url{https://cs-web.bu.edu/faculty/gacs/toomandre-com-backup/my-articles/engmat/NONERG-E.PDF}.

{[}13{]} J. Ricardo G. Mendonça. Monte Carlo investigation of the
critical behavior of Stavskaya's probabilistic cellular automaton.
Physical Review E 83(1), Article 012102 (2011).
\url{https://doi.org/10.1103/PhysRevE.83.012102}.

{[}14{]} O. N. Stavskaya; I. I. Piatetski-Shapiro. Homogeneous networks
of spontaneously active elements. Problemy Kibernetiki 20, 91--106
(1968). In Russian.

\end{document}